\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\operatorname{int}}
\title{\bfseries Nonrecursive degrees of self-maps of a single closed manifold}
\author{Eren Ercan}
\date{4 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every computably enumerable subgroup $H$ of $\Q^\times$, there is a closed connected oriented smooth five-manifold $X$ whose unrestricted self-mapping degrees are precisely $\{0\}\cup(H\cap\Z)$. Every nonzero member is realized by a smooth regular self-covering with cyclic deck group. In particular one fixed manifold has a halting-complete set of self-mapping degrees, even when the input is restricted to positive primes. All such manifolds can be chosen as mapping tori of a single four-dimensional fibre with the same fundamental group and integral homology across all the realizations. A fibre class of positive simplicial seminorm converts every nonzero-degree map to a degree-one map up to sign into the corresponding cyclic cover. The permutation module in the homology of the universal cover then forces its degree to have an encoded ratio. On the four-dimensional fibre, conjugacy among the prime powers of one mapping class acting trivially on integral homology and on the fundamental group up to inner automorphism realizes a universal computably enumerable equivalence relation.
\end{abstract}

\section{Realization of signed degree sets}

For a closed connected oriented manifold $X$, put $D(X)=\{\deg f\mid f:X\to X\text{ continuous}\}$. We call a set computably enumerable when some program enumerates its members, using the usual effective encodings of integers and rational numbers.

\begin{theorem}\label{thm:main}
For every computably enumerable subgroup $H\leq\Q^\times$ there is a closed connected oriented smooth five-manifold $X$ with $b_1(X)=1$ and
\[
D(X)=\{0\}\cup(H\cap\Z).
\]
Every nonzero member is realized by a smooth self-covering with cyclic deck group of order $|\deg f|$.
\end{theorem}

\begin{center}\small
\begin{tabular}{@{}p{.38\linewidth}@{\hspace{.04\linewidth}}p{.52\linewidth}@{}}
\hline
\textbf{Object} & \textbf{What the degree records}\\[2pt]\hline
Self-maps of $X$ & The integral members of the chosen subgroup $H\le\mathbb Q^\times$ (Theorem~\ref{thm:main}).\\[3pt]
Maps $X_m\to X_n$ & The ratio $nd/m$ at each proposed nonzero degree $d$ (Theorem~\ref{thm:tower}).\\[3pt]
Monodromy of one four-manifold & Conjugacy of powers, even with fixed actions on homology and on the outer fundamental group (Corollary~\ref{cor:mappingclass}).\\[3pt]
\hline
\end{tabular}
\end{center}

Equivalently the construction realizes $\{0\}\cup S$ for every computably enumerable multiplicative submonoid $S$ of $\Z\setminus\{0\}$ such that $s,ks\in S$ imply $k\in S$ for integral $k$. Indeed $\langle S\rangle$ consists of quotients of members of $S$, giving $\langle S\rangle\cap\Z=S$. This sufficiency result concerns the self-mapping realization question of Neofytidis, Wang and Wang and of Neofytidis, Sun, Tian, Wang and Wang \cite{NWW,NSTWW}. Every general self-mapping degree set is multiplicative, contains $0,1$, and is computably enumerable by L\"oh and Uschold \cite{LU}. The theorem imposes the quotient condition on the class it realizes.

\begin{corollary}\label{cor:halting}
For every computably enumerable set $A$ of positive primes there is one such $X$ for which the positive self-mapping degrees are the integers all of whose prime factors belong to $A$, and there are no negative degrees. One may also realize both signs of precisely those positive degrees. The membership problem for $D(X)$ has exactly the Turing degree of $A$. In particular one fixed $X$ has a computably enumerable complete degree set under many-one reductions, already on positive prime queries.
\end{corollary}
\begin{proof}
Take the subgroup generated by $A$, adjoining $-1$ for the symmetric version. Factorization gives the upper Turing reduction, and a prime is accepted exactly when it lies in $A$. For the last assertion take $A$ to be the primes indexed by a standard halting set; the prime-index map gives a computable many-one reduction. An enumerator for $D(X)$ follows directly from its displayed description.
\end{proof}

\begin{corollary}\label{cor:geometric}
For each integer $r$ with $|r|>1$, some $X$ as in Theorem~\ref{thm:main} has
\[ D(X)=\{0,1,r,r^2,r^3,\ldots\}. \]
This answers Question~2.5(2) of \cite{NSTWW}.
\end{corollary}
\begin{proof}
The nonzero integers in the subgroup $\langle r\rangle\leq\Q^\times$ are exactly its nonnegative powers. Apply Theorem~\ref{thm:main}.
\end{proof}

The direction of a map in the cyclic tower matters even when the base has only self-degrees $0$ and $1$. For the trivial subgroup $H=\{1\}$, the criterion of Theorem~\ref{thm:tower} reduces to $nd=m$ for a nonzero degree $d$ from $X_m$ to $X_n$. Thus at levels $6$ and $3$ the covering has degree two, and every map in the reverse direction has degree zero. More generally the same test yields
\[
  D(X_m,X_n)\setminus\{0\}=
   \begin{cases}\{m/n\},&n\mid m,\\ \varnothing,&n\nmid m.\end{cases}
\]
For general $H$ the ratio $nd/m$ measures the change of winding that the fibre construction can absorb. Its necessity for arbitrary continuous maps is the content of the rigidity argument.

\section{Rigidity and conjugacy of powers}

\begin{lemma}\label{lem:rigid}
For each computably enumerable $H\leq\Q^\times$ there is a finitely presented group $\Gamma$ with a distinguished infinite-order element $a$ such that
\[
a^u\text{ is conjugate in }\Gamma\text{ to }a^v
\quad\Longleftrightarrow\quad v/u\in H
\qquad(u,v\in\Z\setminus\{0\}).
\]
The group $\Gamma$ is Hopfian, has trivial centre and outer automorphism group, has finite abelianization, is freely indecomposable, and splits nontrivially over a free group.
\end{lemma}
\begin{proof}
Enumerate all nonzero integer pairs $(u_s,v_s)$ with $v_s/u_s\in H$, allowing repeats and dummy pairs $(1,1)$. Take a multiple HNN extension of $\langle a\rangle\cong\Z$ with a fresh stable letter for each relation $t_s^{-1}a^{u_s}t_s=a^{v_s}$. Britton's lemma gives infinite order of $a$. Conjugacy among its powers is precisely the equivalence relation generated by $ku_s\leftrightarrow kv_s$ for $k\ne0$: a pinch in $w^{-1}a^m w$ removes the first opposing letters of a reduced conjugator while making one rewrite. The product of the ratios along a rewrite path belongs to $H$. Conversely every desired pair occurs as a defining relation.

The $t_s$ freely generate a subgroup $F$, since the quotient killing $a$ retracts onto the free group on these letters. No nontrivial power of $a$ is conjugate into $F$. Amalgamate with the free group on $x,y$ via $t_s=x^{-s}yx^s$, a free basis of the indicated subgroup. The amalgamated-product normal form preserves the conjugacy relation among the powers of $a$, as no such power can cross the edge subgroup. Eliminating the $t_s$ gives a recursive presentation on three generators. The Frattini embedding theorem of Olshanskii and Sapir \cite{OS} places this group in a finitely presented group $J$ without adding any conjugacies between its elements.

Apply the explicit construction in Bridson and Short \cite[Theorem A, Corollary 2.2, Proposition 5.1]{BS} to $J$. Its preliminary steps take free products with free groups preserving all conjugacies in $J$. Writing $J'$ for the resulting central vertex group, the final group is
\[
\Gamma=A_1*_{F_1}J'*_{F_2} A_2 .
\]
The group is finitely presented, complete and Hopfian by their theorem. Each copy of $F_i$ is malnormal in its leaf $A_i$. Thus the central vertex group is conjugacy-closed: a reduced excursion of a conjugating word across a leaf and back, carrying a nontrivial element to the opposite side, would require two nontrivial elements of $F_i$ to be conjugate by an element of $A_i\setminus F_i$. Equivalently, one can remove excursions successively using the conjugacy theorem for amalgams. This gives the required condition on powers in $\Gamma$.

The two leaf groups have Serre's property FA, generate $\Gamma$, and meet in a noncyclic subgroup by the construction. Their finite abelianizations therefore generate the finitely generated abelianization of $\Gamma$, which is finite. In an action on a tree with trivial edge stabilizers each leaf fixes a vertex; the nontrivial intersection forces the vertices to coincide. This excludes a nontrivial free product. The displayed decomposition itself is a nontrivial splitting over a free group.
\end{proof}

\begin{lemma}\label{lem:uniform}
One group $\Gamma$ in Lemma~\ref{lem:rigid} suffices simultaneously for all computably enumerable subgroups $H_e$ of $\Q^\times$, using designated elements $a_e$ in place of $a$.
\end{lemma}
\begin{proof}
Enumerate all programs that list nonzero rationals, taking $H_e$ to be the group generated by the output of program $e$. Enumerating finite products and inverses makes membership in all rows uniformly enumerable. In the free group $F(b,c)$ put $a_e=bc^{e+1}$. The abelianizations $(1,e+1)$ lie on distinct rational lines, so conjugacy between nonzero powers of $a_e$ and $a_j$ is possible in this base only for $e=j$ with equal signed exponents. Form the multiple HNN extension with a distinct edge $a_e^u\sim a_e^v$ for each enumerated triple $(e,u,v)$ with $v/u\in H_e$. The Britton argument of Lemma~\ref{lem:rigid} now includes conjugation in the base at each pinch. The abelianization test forces every pinch originating at a power of $a_e$ to use that same row, with the required exponent on entering the edge. The same test applies at the terminal base conjugation. All desired pairs occur, so the conclusion holds for every $e$. The retraction killing $b,c$ still embeds the free subgroup on the stable letters and prevents any conjugate of a nontrivial power of an $a_e$ from lying in it. The finite-generator compression, Frattini embedding and Bridson--Short construction are then performed once for all rows. The words $bc^{e+1}$ give a computable list of designated elements.
\end{proof}

\begin{lemma}\label{lem:chiral}
There is a closed connected oriented aspherical four-manifold $Q$ such that $\|Q\|>0$, $b_1(Q)=0$, and $L=\pi_1 Q$ is Hopfian, centreless, and freely indecomposable. Every automorphism of $L$ induces the identity on $H_4(L;\Z)$. The group does not split nontrivially over a free group.
\end{lemma}
\begin{proof}
Take a fake projective plane, for example Mumford's surface. It is a compact quotient of the complex two-ball and has the Betti numbers of $\mathbb CP^2$ \cite{PY}. Its complex hyperbolic metric has negative sectional curvature, so the simplicial volume is positive \cite{Gromov}. The torsion-free cocompact lattice $L$ in $\mathrm{PU}(2,1)$ is centreless (as a nonelementary torsion-free hyperbolic group) and finitely generated and linear, hence residually finite and Hopfian. By asphericity every automorphism is realized by a homotopy equivalence of $Q$. Its degree must be positive, since the nonsingular intersection form on the rational one-dimensional $H^2(Q;\Q)$ is definite and cannot be isomorphic to its negative.

For a nontrivial reduced splitting of $L$ over a free group, the vertex stabilizers have infinite index. For an amalgam this follows from its coset tree. For an HNN splitting the exponent map to $\Z$ vanishes on the vertex group. Their $H_4$ groups vanish because the corresponding covers of $Q$ are noncompact. The free edge group has zero $H_3$. The Bass--Serre homology sequence would then give $H_4(L;\Z)=0$, contradicting the orientation class. This also excludes a nontrivial free product.
\end{proof}

Put $G=\Gamma*L$. Both factors are freely indecomposable and they are nonisomorphic by their splitting properties. Grushko uniqueness, or the Kurosh subgroup theorem applied to an automorphism and its inverse, shows that every automorphism of $G$ preserves the two conjugacy classes of free factors. After the target factor is conjugated back to $\Gamma$, its restriction to $\Gamma$ is inner. Its restriction on the $L$ factor, upon the analogous identification, preserves the fundamental class of $Q$. The group $G$ is centreless, has finite abelianization and is Hopfian by the theorem of Dey and Neumann on free products of finitely generated Hopfian groups \cite{DN}. In particular every surjective endomorphism of $G\times\Z$ is an automorphism. Indeed a surjection takes the centre into the centre and hence induces an epimorphism on the quotient $G$, which is an isomorphism. The homomorphism from the $G$ factor into the $\Z$ factor is zero, and the induced endomorphism of $\Z$ is multiplication by $1$ or $-1$. In these coordinates each such automorphism is $(g,z^k)\mapsto(\alpha(g),z^{\varepsilon k})$, with $\alpha\in\operatorname{Aut}(G)$ and $\varepsilon=\pm1$.

\section{A manifold and its cyclic covers}

Let $B_0$ be the smooth four-dimensional boundary of a five-dimensional thickening of a finite presentation complex of $\Gamma$. Such a thickening can be a regular neighbourhood after embedding in $\R^5$, or a handlebody with a zero-handle, one-handles for the generators and two-handles for the relations. Dual handles have indices at least three, so $\pi_1B_0=\Gamma$. The regular-neighbourhood model gives a stably parallelizable $B_0$. Set $B=B_0\# Q$ and keep a punctured copy of $B_0$ in $B$. Its spin structure will be used only along loops and homotopies in this punctured copy.

Fix a smooth loop $\gamma:\R/\Z\to B_0\setminus\ind D^4\subset B$ representing $a$, and for $m\ge1$ consider its graph $t\mapsto(\gamma(mt),t)$ in $B\times S^1$. The graph is embedded even if $\gamma$ has self-intersections. The normal directions can be taken to be the vertical tangent spaces of $B$. Trivialize them along the graph by a frame which lifts to a closed frame in the spin bundle. This specifies exactly one homotopy class of oriented framings; its compatibility under covers will be used below.

Set $P=S^2\times S^2$ and $P^\circ=P\setminus\ind D^4$. Remove a framed vertical tube $D^4\times S^1$ about the graph and replace it by $P^\circ\times S^1$, gluing along $S^3\times S^1$ so the fibre gets the oriented connected sum $B\#P$. Denote the resulting smooth five-manifold by $X_m$, and put $X=X_1$. Projection to the time circle persists. Van Kampen gives
\[
\pi_1X_m=G\times\langle z\rangle,\qquad
H^1(X_m;\Z)=\Z u_m ,
\]
where $u_m$ is the pullback of the positive orientation class of the circle. General position gives the unchanged fundamental group of the complement of the graph, and the boundary maps isomorphically on fundamental groups into the inserted piece. Take $u=u_1$. The class $F=\mathrm{PD}(u)$ is represented by a fibre $B\#P$ and generates $H_4(X;\Z)\cong\Z$.

Pullback by the standard degree-$m$ covering of the time circle produces $X_m$ with a natural covering $q_m:X_m\to X$. The lift of the old graph is one graph $t\mapsto(\gamma(mt),t)$. The pullback normal frame still closes in the spin bundle, so it is the required framing. This identifies the deck group with $\Z/m$ and in the normalized fundamental groups
\[
(q_m)_*(g,z^k)=(g,z^{mk}).
\]
There are compatible maps $\rho_m:X_m\to Q$. First pinch the new piece into the old tube fibrewise, then project to $B$ and pinch $B_0$ out of $B=B_0\#Q$. The first map uses any map $P^\circ\to D^4$ with the prescribed boundary identification, which exists by the collar and contractibility of the disk. The $\rho_m$ induce the projection $G\times\Z\to L$ and take the oriented fibre class to $[Q]$. In particular the real singular $\ell^1$ seminorm satisfies
\[
0<\|Q\|\leq\|F\|_1<\infty .
\]

\begin{lemma}\label{lem:module}
With rational coefficients, as a module for $\Delta=G\times\langle z\rangle$,
\[
H_2(\widetilde X_m;\Q)\ \cong\
V\ \oplus\ \Q[\Delta/\langle(a^m,z)\rangle]^{\oplus 2},
\qquad V=H_2(\widetilde B;\Q).
\]
The central time generator $z$ acts trivially on $V$ and has no nonzero fixed vector on the second summand. The notation $\Q[\Delta/J]$ means finitely supported rational functions on the cosets.
\end{lemma}
\begin{proof}
Before replacement the universal cover is $\widetilde B\times\R$, with $z$ acting by translation on $\R$ and trivially on homology. The graph subgroup $\langle(a^m,z)\rangle$ injects in $\Delta$, so its lifted tubes are $D^4\times\R$ indexed by the indicated cosets. The interfaces $S^3\times\R$ have vanishing first and second homology. Equivariant Mayer--Vietoris gives $H_2$ of the complement identified with $V$ and, after replacement, its direct sum with the second homologies of $P^\circ\times\R$ over the cosets. Each added summand is $\Q^2$ and its stabilizer acts trivially on it, by the product form of the inserted piece. The central element $z$ has only infinite orbits on the coset set: if a nonzero power of $z$ lay in a conjugate of $\langle(a^m,z)\rangle$, the $G$ projection would contradict the infinite order of $a$. Finite support proves the last statement.
\end{proof}

\section{All mapping degrees in the cyclic family}

For oriented closed manifolds $Y,Z$ of the same dimension write $D(Y,Z)$ for the degrees of all continuous maps $Y\to Z$.

\begin{theorem}\label{thm:tower}
For the manifolds just constructed, at all positive integers $m,n$,
\[
 D(X_m,X_n)=\{0\}\ \cup\
 \{d\in\Z\setminus\{0\}\mid nd/m\in H\}.
\]
Every displayed nonzero degree is realized by a smooth covering with cyclic deck group. In particular the homotopy, homeomorphism and diffeomorphism types of $X_m,X_n$ agree exactly when $n/m$ or $-n/m$ belongs to $H$.
\end{theorem}
\begin{proof}
Suppose $f:X_m\to X_n$ has nonzero degree $d$. Write $f^*u_n=\lambda u_m$ and $F_j=\mathrm{PD}(u_j)$. Naturality of cap product gives
\[
 \lambda f_*F_m=d F_n .
\]
Consequently $\lambda\ne0$ and $f_*F_m=(d/\lambda)F_n$ with $d/\lambda$ integral. All fibre classes have the same seminorm. Indeed $(q_j)_*F_j=F$ and the transfer of $F$ is $jF_j$, by summing the $j$ lifts of one fibre. Transfer on chains has $\ell^1$ operator norm at most $j$, while pushforward has norm at most one. Thus $\|F_j\|_1=\|F\|_1>0$. Nonincrease under $f$ proves $|d/\lambda|\le1$. It follows that $|\lambda|=|d|=:k$.

The image of $\pi_1(f)$ lies in the $k$-cyclic subgroup by the equality for $f^*u_n$. Lift $f$ to $\bar f:X_m\to X_{nk}$, using the normalized degree-$k$ cover $X_{nk}\to X_n$. Its degree is $d/k=\pm1$. A degree-one map up to sign induces a surjection on fundamental groups: lift to the cover of its image, use zero top homology if that cover is infinite, and divisibility of degree by the sheet number otherwise. Since both groups are identified with $\Delta$, Hopficity proved above makes $\bar f_*$ an isomorphism of the form $(\alpha,\varepsilon)$, where $\varepsilon=\lambda/k$.

The projection $r:\Delta\to L$ kills $\Gamma$ and $z$. The automorphism $\alpha$ preserves the conjugacy classes of the factors $\Gamma,L$. Consequently $r\bar f_*$ agrees with $\beta r$ up to inner automorphism of $L$ for an automorphism $\beta$ of $L$. Passing from $\bar f$ to $f$ leaves this equation unchanged. As $Q$ is aspherical, $\rho_nf$ is homotopic to $h_\beta\rho_m$, where $h_\beta$ realizes $\beta$ on $Q$. By Lemma~\ref{lem:chiral}, $h_\beta$ has degree $+1$. Since both $\rho_j$ carry $F_j$ to $[Q]$, it follows that $d/\lambda=1$. Thus $\lambda=d$ and $\varepsilon k=d$.

The lift $\widetilde f:\widetilde X_m\to\widetilde X_{nk}$ to universal covers is proper and has degree $d/k$ in locally finite top-dimensional homology. Indeed the pullback of the target universal cover under $\bar f$ is the source universal cover, by the induced isomorphism on fundamental groups. Properness follows by pulling back compact sets over the compact domain of $\bar f$. The local-degree computation over a regular value, after smooth approximation on the closed bases, gives degree $d/k$ also upstairs. Hence $\widetilde f_*$ is surjective on ordinary $H_2$ over $\Q$. Explicitly, duality between compactly supported cohomology and ordinary homology, and the cap-product projection formula for proper maps, give
\[
 \widetilde f_*\big([\widetilde X_m]\frown\widetilde f^*\eta\big)
 =(d/k)[\widetilde X_{nk}]\frown\eta,\qquad
 \eta\in H^3_c(\widetilde X_{nk};\Q).
\]
The displayed fundamental classes are locally finite. This step only uses a nonzero induced homomorphism in degree two.

By Lemma~\ref{lem:module}, projection of this surjection to the target permutation summand kills the background module $V$: its image would be fixed by $z^\varepsilon$, which has no nonzero fixed vectors there. Thus some standard basis element in the source permutation summand has nonzero image in the target permutation summand. That image is fixed by the image of its stabilizer, which up to conjugation is $\langle(\alpha(a^m),z^\varepsilon)\rangle$. Its support is finite and nonempty, so at least one coset of $\langle(a^{nk},z)\rangle$ has finite orbit under this stabilizer. For some positive integer $\ell$ and some $g\in G$, comparison of the $\Z$ coordinates yields
\[
 \alpha(a^{m\ell})=g a^{nk\varepsilon\ell}g^{-1}
                 =g a^{nd\ell}g^{-1}.
\]
The restriction of $\alpha$ to $\Gamma$ is inner up to conjugation, while a free factor acquires no conjugacies in the free product. Lemma~\ref{lem:rigid} now gives $nd/m\in H$.

Conversely, suppose $nd/m\in H$, let $k=|d|$ and set $\varepsilon=\operatorname{sign}(d)$. Lemma~\ref{lem:rigid} gives a free homotopy of loops in the punctured summand $B_0\setminus\ind D^4$ between the $m\varepsilon$ power of $\gamma$ and its $nk$ power. The diffeomorphism $(b,t)\mapsto(b,\varepsilon t)$ of $B\times S^1$ first takes the graph of the $m$ power to the graph parametrized by the $m\varepsilon$ power over the positively oriented time coordinate. The free homotopy then gives an isotopy through graphs, all transverse to the fibres. The vertical spin framings agree at the ends: a spin-trivialization extends along the homotopy cylinder, and the closed-lift framing class is preserved under reversal and under repeated traversal. One can take a fibre-preserving isotopy through framed vertical tubes by extending their velocities inside each fibre. Isotopy extension, followed by the product identification on the inserted $P^\circ$ pieces, thus identifies $X_m$ diffeomorphically with $X_{nk}$, of degree $\varepsilon$. Composing with the degree-$k$ cyclic cover of $X_n$ proves sufficiency, with the asserted deck group. The constant map gives zero. A homotopy equivalence has degree $\pm1$, and the converse construction realizes each such degree by a diffeomorphism. This proves the final assertion as well as Theorem~\ref{thm:main}.
\end{proof}

\section{Recognition and domination in one cyclic family}

\begin{corollary}\label{cor:recognition}
There is one fixed closed oriented smooth five-manifold $X$ with $D(X)=\{0,1\}$ and a computable list of all its canonical positive-prime cyclic covers $X_{p_i}$ with the following property. For a universal computably enumerable equivalence relation $U$ on the indices,
\[
 D(X_{p_i},X_{p_j})=
 \begin{cases}\{0,1\}&iUj,\\ \{0\}&\text{otherwise}.\end{cases}
\]
Equivalent indices give orientation-preservingly diffeomorphic covers. Consequently, even for the prime-sheeted cyclic covers of this fixed inflexible manifold, domination, homotopy equivalence, homeomorphism and diffeomorphism all induce $U$. Every member itself has self-mapping degrees $\{0,1\}$. All members have the same fundamental group and rational Betti numbers.
\end{corollary}
\begin{proof}
A universal computably enumerable equivalence relation $U$ is obtained by taking the disjoint union of the equivalence closures of all program-enumerated binary relations. Every enumerable equivalence relation embeds by mapping each input to its copy in the appropriate row. Index all positive primes as $p_i$. Take
\[
 H=\langle p_i/p_j \mid iUj\rangle\le\Q^\times_{>0}.
\]
Using prime valuations, the group of positive rationals is free abelian on the primes. The displayed subgroup is the kernel of the map to the free abelian group on the $U$-classes that sends $p_i$ to its class. For an element in the kernel, collect the finitely many primes in its support by class, and express each block of sum zero as a product of differences of basis elements in the same class. In particular all elements of $H$ have total valuation zero. Thus $H\cap\Z=\{1\}$. If $p_jd/p_i\in H$, we get $d>0$ and its total prime valuation is zero, forcing $d=1$. Finally $p_j/p_i\in H$ exactly when $iUj$. Apply Theorem~\ref{thm:tower}. The cyclic covers have computable finite descriptions once a finite triangulation of $X$ and its fixed epimorphism to $\Z$ are chosen. One takes the cover given by this homomorphism modulo the input prime. For the Betti assertion, all the fibres are $Y=B\#P$. Besides the fibrewise pinch to $B$, there is a fibrewise map to $P$ which takes the old complementary piece into a disk by collapsing a boundary collar and takes the inserted $P^\circ$ identically to $P^\circ$. The restrictions of these two maps to a fibre are the connected-sum pinch maps. Their pullbacks supply a rational cohomology basis of $Y$ in each degree, including the common top class. Thus all basis elements extend across $X_m$, and Leray--Hirsch makes the Betti numbers those of $Y\times S^1$.
\end{proof}

\begin{corollary}\label{cor:mappingclass}
There are a fixed closed connected oriented smooth four-manifold $Y$ and one mapping class $[h]\in\pi_0\operatorname{Diff}^+(Y)$ such that $h$ acts identically on integral homology and induces an inner automorphism on $\pi_1Y$, while
\[
 [h]^{p_i}\ \text{is conjugate to}\ [h]^{p_j}
       \text{ in }\pi_0\operatorname{Diff}^+(Y)
 \quad\Longleftrightarrow\quad iUj .
\]
The same equivalence holds in $\pi_0\operatorname{Diff}(Y)$. The inputs are the exponents, with the manifold and diffeomorphism fixed.
\end{corollary}
\begin{proof}
Use the family of Corollary~\ref{cor:recognition}. The fixed fibre is $Y=B\#(S^2\times S^2)$. Take an oriented monodromy $h$ of $X\to S^1$. Pullback by the standard degree-$m$ time cover identifies $X_m$ with the mapping torus of $h^m$. The two fibrewise pinch maps used above extend the maps $Y\to B$ and $Y\to P$ over $X$. Hence precomposition with $h$ fixes their homotopy classes, since carrying the fibre around the time circle homotopes its inclusion to its composite with $h$. Their combined map on homology
\[
 H_k(Y;\Z)\longrightarrow H_k(B;\Z)\oplus H_k(P;\Z)
\]
is injective for every $k$: for $0<k<4$ it is the connected-sum direct-sum isomorphism, and for $k=0,4$ it is diagonal with compatible orientations. This proves that $h_*$ fixes all integral homology, including torsion. The fundamental group of the fibre identifies with $G$ in $G\times\Z=\pi_1 X$ via the pinch to $B\times S^1$, and the time map is projection onto $\Z$. A lift of the time generator acts on $G$ by an inner automorphism, giving the asserted trivial outer action.

If $n/m\in H$, the positive, degree-one case in the converse of Theorem~\ref{thm:tower} gives a fibre-preserving oriented diffeomorphism $X_m\to X_n$ covering the identity on the time circle. Such a map between mapping tori gives conjugacy of the monodromies up to isotopy: trivialize over an interval, so its endpoint fibre maps are isotopic and are identified by the monodromies. Conversely, conjugacy of the mapping classes gives a bundle diffeomorphism of the two mapping tori by the same clutching description. If the fibre conjugator preserves orientation then its total degree is $+1$. An orientation-reversing conjugator would instead give degree $-1$, excluded for this family by Theorem~\ref{thm:tower} and $H\subset\Q_{>0}^\times$. For $m=p_i$, $n=p_j$, the condition $n/m\in H$ is exactly $iUj$.
\end{proof}

\begin{corollary}\label{cor:fixedfibre}
A single closed oriented smooth four-manifold $Y$ and a single finitely presented group $\Delta$ suffice for all the signed spectra in Theorems~\ref{thm:main} and \ref{thm:tower}. Specifically, for each computably enumerable $H_e\leq\Q^\times$ there is a monodromy $h_e$ of this fixed $Y$ such that its mapping torus and all its canonical cyclic covers have fundamental group $\Delta$ and the integral homology groups of $Y\times S^1$, and satisfy the corresponding signed tower formula with $H=H_e$. Each $h_e$ acts identically on integral homology and trivially in $\operatorname{Out}(\pi_1Y)$. One may include the universal prime-power conjugacy family of Corollary~\ref{cor:mappingclass} in the same choice of $Y$.
\end{corollary}
\begin{proof}
Use the one group of Lemma~\ref{lem:uniform} to fix $B_0$, hence $B$, $Y=B\#P$ and $\Delta=G\times\Z$. For the $e$th monodromy replace the tube of the graph representing $a_e$. The earlier proofs now apply to its row and every positive power of its monodromy. The integral cohomology restriction from each mapping torus to its fibre splits in every degree: the two global pinch maps extend the two summands in the connected-sum cohomology decomposition for degrees one through three, and the pinch to $B$ extends the generator in degrees zero and four. These extensions are homomorphisms on integral cohomology, including torsion. Since the monodromy is cohomologically trivial, the Wang sequence consequently gives
\[
 H^k(X_m;\Z)\cong H^k(Y;\Z)\oplus H^{k-1}(Y;\Z)
\]
in each row and at each level. Integral Poincar\'e duality gives the corresponding homology assertion. Different rows use different mapping tori of the same fibre.
\end{proof}

The same argument with $H$ generated by any desired enumerable prime set in Corollary~\ref{cor:halting} gives arbitrary computably enumerable Turing degrees while holding the dimension fixed. The theorem leaves the realization question for computably enumerable monoids failing integral quotient closure open. The fundamental group in this construction carries its undecidability.

\raggedright


\begin{thebibliography}{9}
\bibitem{BS} M.~R. Bridson and H. Short, Complete embeddings of groups, \emph{Bull. Aust. Math. Soc.} 110 (2024), 136--144. \href{https://doi.org/10.1017/S0004972723001442}{doi:10.1017/S0004972723001442}.
\bibitem{NWW} C. Neofytidis, S. Wang and Z. Wang, Realising sets of integers as mapping degree sets, \emph{Bull. Lond. Math. Soc.} (2023). \href{https://doi.org/10.1112/blms.12813}{doi:10.1112/blms.12813}.
\bibitem{DN} I.~M.~S. Dey and H. Neumann, The Hopf property of free products, \emph{Math. Z.} 117 (1970), 325--339. \href{https://doi.org/10.1007/BF01109851}{doi:10.1007/BF01109851}.
\bibitem{Gromov} M. Gromov, Volume and bounded cohomology, \emph{Publ. Math. IH\'ES} 56 (1982), 5--99. \href{https://doi.org/10.1007/BF02685004}{doi:10.1007/BF02685004}.
\bibitem{LU} C. L\"oh and M. Uschold, $L^2$-Betti numbers and computability of reals, Appendix A, Proposition A.1. \href{https://arxiv.org/abs/2202.03159}{arXiv}.
\bibitem{NSTWW} C. Neofytidis, H. Sun, Y. Tian, S. Wang and Z. Wang, On the realisation problem for mapping degree sets, \href{https://arxiv.org/abs/2303.11922}{arXiv:2303.11922}.
\bibitem{PY} G. Prasad and S.-K. Yeung, Fake projective planes, \emph{Invent. Math.} 168 (2007), 321--370, with addendum in \emph{Invent. Math.} 182 (2010), 213--227. \href{https://www.math.purdue.edu/~yeungs/papers/fpp.pdf}{Revised paper}.
\bibitem{OS} A.~Yu. Olshanskii and M.~V. Sapir, The conjugacy problem and Higman embeddings, \emph{Mem. Amer. Math. Soc.} 170 (2004), no.~804. \href{https://arxiv.org/abs/math/0212227}{arXiv:math/0212227}.
\end{thebibliography}
\end{document}